\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=18mm,vmargin=20mm,headheight=15pt,headsep=10pt,footskip=26pt]{geometry}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs}
\usepackage{xcolor,tikz,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{173449}
\definecolor{jade}{HTML}{006863}
\definecolor{rust}{HTML}{AA421D}
\definecolor{slate}{HTML}{4B6172}
\definecolor{linecol}{HTML}{AFC2C8}
\definecolor{pale}{HTML}{DDEFEF}
\definecolor{warm}{HTML}{FBE8D8}
\hypersetup{colorlinks=true,linkcolor=jade,citecolor=jade,urlcolor=jade,
 pdftitle={Boundary Reconstruction from Wire Costs in the Asymptotic Spectrum of Tensors},
 pdfauthor={Jiankun Su},pdfkeywords={asymptotic spectrum, inverse problem, graph tensors, boundary reconstruction, angle defect}}
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt,leftmargin=1.65em}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\RR}{\mathbb R}

\newcommand{\cM}{\mathcal M}
\newcommand{\cost}{\mathcal C}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cat}{\operatorname{CAT}(0)}
\newcommand{\mix}{\mathcal D}

\newcommand{\ve}{\varepsilon}
\newcommand{\key}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\url{https://hexagonmath.org/#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Boundary Reconstruction from Wire Costs\\[4pt]
in the Asymptotic Spectrum of Tensors\par}
\vspace{12pt}
{\large Jiankun Su\par}\vspace{3pt}
{\small Independent Researcher\par}\vspace{4pt}
{\small 20 December 2026\par}
\end{center}

\begin{abstract}
We study an inverse problem on a rectangular grid of binary wires.
Nearest neighbors supply the wires. Each face requests equal positive
weights on its two diagonals, with the weight varying from face to face.
We add a demand of strength $q$ between boundary sites and observe
the minimum asymptotic cost. Both the marginal cost at zero and the
limiting cost per unit at infinity are independent of the weights.
The saving over separate provision, however, converges to
$2(\sqrt2-1)$ times the total weight in the rectangle spanned by the
sites, with error of sharp order $1/q$. Two adjacent sides give stable
recovery at one sufficiently large load. On a strip, exact observations
at opposite corners on any infinite set of positive loads determine
the multiset of weights. For a four-face family with unequal diagonal
weights, three limiting savings recover the magnitude of the interior
angle defect. The metric proofs use comparison inequalities and
Euclidean placements. Their tensor interpretation uses recent results
on the asymptotic spectrum.
\end{abstract}
\noindent{\small\textbf{Keywords}\enspace boundary reconstruction, graph tensors,
inverse problems, metric geometry}

\section{Introduction}
\label{sec:intro}
Take two sites three steps apart horizontally and four vertically.
The first increment of demand between them costs five units per unit
of demand. At high loads the cost per unit approaches seven. Both
numbers depend only on the endpoints. How much can we learn about
the existing demands from the saving when we supply them jointly?

A wire shares one binary label between two sites. Nearest neighbors
supply wires at unit cost, and each face $f$ requests weight $J_f>0$
on each diagonal, with all labels independent. Write $C$ for the minimum
cost per copy and $B_{uv}(q)$ for the new minimum after adding weight
$q$ between $u$ and $v$. The rule in Section~\ref{sec:model} charges
the peak supply across summands of a tensor decomposition. If the
shortest path has $k$ edges, the added demand alone costs $qk$, giving
the saving
\begin{equation}\label{eq:deficit}
 D_{uv}(q)=C+qk-B_{uv}(q).
\end{equation}
For network tomography this distinction matters. An observer with access
only to boundary sites could vary the load at selected pairs to locate
regions of high demand, even when all marginal prices agree.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.79cm,y=.79cm,font=\small]
\begin{scope}
 \fill[pale] (0,0) rectangle (3,2);
 \draw[step=1,linecol] (0,0) grid (4,3);
 \foreach \i in {0,...,3}\foreach \j in {0,...,2}{
  \draw[linecol!80,thin] (\i,\j)--++(1,1);
  \draw[linecol!80,thin] (\i+1,\j)--++(-1,1);}
 \draw[jade,line width=1.3pt] (0,3)--(0,0)--(4,0);
 \draw[rust,line width=1.5pt] (0,2)--(1,1)--(2,1)--(3,0);
 \foreach \x in {0,...,4}\foreach \y in {0,...,3}
  \fill[slate] (\x,\y) circle (1.5pt);
 \foreach \x/\y/\pos/\name in {0/2/left/u,3/0/below/v}{
  \fill[rust] (\x,\y) circle (3pt) node[\pos=2pt] {$\name$};}
 \node[ink] at (2,3.52) {Two boundary sites};
\end{scope}
\begin{scope}[shift={(6.1,0)}]
 \fill[pale] (0,0) rectangle (3,2);
 \draw[step=1,linecol] (0,0) grid (4,3);
 \foreach \x in {0,...,3}\foreach \y in {0,...,2}{
   \pgfmathtruncatemacro{\a}{\x+1}\pgfmathtruncatemacro{\b}{\y+1}
   \node[ink] at (\x+.5,\y+.5) {$J_{\a\b}$};}
 \draw[jade,line width=1.3pt] (0,2) rectangle (3,0);
 \node[ink] at (2,3.52) {Six face weights};
 \node[below=3pt,jade] at (2,0) {$D_{32}(\infty)/\alpha$};
\end{scope}
\begin{scope}[shift={(12.2,0)}]
 \fill[warm] (2,1) rectangle (3,2);
 \draw[step=1,linecol] (0,0) grid (4,3);
 \draw[rust,thick] (2,1) rectangle (3,2);
 \node[rust] at (2.5,1.5) {$J_{32}$};
 \node[ink] at (2,3.52) {One recovered weight};
 \node[below=3pt,rust] at (2,0) {$(\mix D(\infty))_{32}/\alpha$};
\end{scope}
\end{tikzpicture}
\caption{The accessible sides meet at the lower left. The highlighted
route uses two face diagonals, each replacing two grid steps. In the
strong-load limit every shortest grid route between the chosen sites
saturates. Four overlapping rectangle sums isolate one face.}
\label{fig:rectangle}
\end{figure}

Our main result makes this observation quantitative. Set
$\alpha=2(\sqrt2-1)$. If $u,v$ span an $a$ by $b$ rectangle $R$ with
$a,b\ge1$, then for every $q>0$,
\begin{equation}\label{eq:main}
 0<\alpha\sum_{f\in R}J_f-D_{uv}(q)
 \le \frac{a+b-1}{q}\sum_{f\in R}J_f^2 .
\end{equation}
The error has order $1/q$ for each fixed array (Theorem~\ref{thm:rect}).
The limiting saving is independent of all exterior weights.

Varying the endpoints along adjacent sides gives the rectangle sums
in Figure~\ref{fig:rectangle}. At a single sufficiently large load the
inverse is already Lipschitz on a fixed positive weight range
(Theorem~\ref{thm:inverse}).

On a strip, one pair of opposite corners determines the weights up to
permutation (Theorem~\ref{thm:multi}). Unequal diagonal weights can make
exterior faces visible. We use this effect to measure the interior
angle defect on a two-by-two grid (Theorem~\ref{thm:angle}).

\subsection{Context and scope}
Strassen's asymptotic spectrum relates tensor restriction to families of
monotone functionals \cite{Strassen}. We use the Euclidean realization,
geodesic extension and curvature results of OpenAI \cite{OAI}.
The direct-sum comparison used below closely follows the replacement
arguments of \cite[pp.~37 and~60--61]{OAI}. Related work treats the
optimization of weighted graph tensors at a spectral point
\cite{Zhou}, the asymptotic rank of graph tensors \cite{Tomar}, and
restriction rates between direct sums of four-party wire products
\cite{Houlberg}. Our inverse problem fixes the supply graph and asks how
the optimized cost changes under a family of additional demands.

Curtis and Morrow recover resistances on rectangular networks from
boundary measurements \cite{CM}. In additive network tomography,
link metrics enter path sums \cite{Ma}. Boundary rigidity results of
Haslegrave \cite{Haslegrave} and Chalopin and Chepoi \cite{CC}
reconstruct combinatorial structure from graph distances. In our
problem the graph distances are known and every measurement requires a
fresh optimization. We must first show why these optimal values encode
rectangle sums. Once available, the sums can be inverted by differencing.

The loss of order on a strip recalls the rearrangement ambiguity in
travel-time tomography of layered media \cite{Baek}. Here we can
identify precisely what survives rearrangement. A second comparison
concerns curvature. Notik \cite[Theorems~5 and~6]{Notik} studies
overlapping four-site configurations and recovers Gaussian curvature
from a small-scale minimum on a smooth Hadamard surface. Our surface
is assembled from local optimal prices on nine fixed sites. We vary
the load to measure the defect at the central vertex.

A possible use is to choose observation sites in algebraic models
of entanglement distribution. A binary wire is an unnormalized
entangled pair, but the permitted linear maps and cancellations do
not specify a physical protocol. Our results assume access to optimal
asymptotic costs. A finite load fixes a demand ratio and leaves the
block length unbounded.

\section{The cost model and its metric form}\label{sec:model}
\subsection{Products of independent wires}
Let $G=(V,E)$ be a connected finite simple graph with at least two
vertices. Work over $\RR$. At each vertex all factors are grouped into
one local vector space. For distinct $u,v\in V$, let $E_{uv}$ be
$e_0\otimes e_0+e_1\otimes e_1$ at those sites, with a trivial factor
at every other site. Write $X\preceq Y$ if a tensor product of local
linear maps sends $Y$ to $X$. No positivity restriction is imposed.

For nonnegative integer multiplicities $w=(w_{uv})_{\{u,v\}\subset V}$
let $T(w)=\bigotimes_{u<v}E_{uv}^{\otimes w_{uv}}$, using any ordering
of $V$. Every copy carries an independent label. Write $T_E(b)$ for
the analogous product using only supply edges.
\begin{definition}\label{def:cost}
For a nonzero tensor $T$, consider exact decompositions
\[
 T^{\otimes n}=\sum_{s=1}^{N_n} X_{n,s},\qquad
 X_{n,s}\preceq T_E(b_{n,s}),\qquad
 \log_2 N_n=o(n),
\]
where each $b_{n,s}$ is a vector of nonnegative integers. Define
\[
 \cost_G(T)=\inf\limsup_{n\to\infty}
     \frac{1}{n}\max_{1\le s\le N_n}\sum_{e\in E} b_{n,s,e}.
\]
The infimum is over such sequences. For products write
$\cost_G(w)=\cost_G(T(w))$.
\end{definition}
The ordinary sum permits cancellation. Each summand has the same
budget but may spend it on different edges. To see how this freedom
affects the cost, let $F$ be a spectral point on $V$, a nonnegative
functional preserving zero and the unit, additive on direct sums,
multiplicative on tensor products and monotone under $\preceq$.
Write $h_F=\log_2 F$ on nonzero tensors and put
\[
 d_F(u,v)=h_F(E_{uv}),\qquad L_F=\max_{e\in E}d_F(e),\qquad
 \rho_F=d_F/L_F .
\]
A block of $b$ wires may be assigned to any edge. The direct sum
$Y_b=\bigoplus_{e\in E} E_e^{\otimes b}$ records these alternatives.
Its price per wire satisfies
\[
 L_F\le b^{-1}h_F(Y_b)
   =b^{-1}\log_2\sum_{e\in E}2^{b d_F(e)}
   \le L_F+b^{-1}\log_2|E| .
\]
Thus the most expensive edge at each $F$ sets the scale. Expanding a
power of $Y_b$ lets each summand choose its own sequence of edges.

Set $d_F(u,u)=0$. Restricting the all-site binary diagonal to a pair
gives $d_F(u,v)\le1$, and contracting two wires at a common endpoint
gives the triangle inequality. Every nonzero tensor restricts to the
unit, so prices are nonnegative. On a spanning tree, requiring equality
of incident labels at each vertex produces the all-site binary diagonal.
Consequently $(|V|-1)L_F\ge1$.

\begin{prop}[Spectral representation]\label{prop:rep}
For any nonzero tensor $T$ and wire product $T(w)$,
\begin{equation}\label{eq:cost}
 \cost_G(T)=\max_F\frac{h_F(T)}{L_F},\qquad
 \cost_G(w)=\max_F\sum_{u<v}w_{uv}\rho_F(u,v).
\end{equation}
The second expression gives a continuous homogeneous extension to all
nonnegative real weights.
\end{prop}
\begin{proof}
Each coordinate $F(T)$ lies between zero and tensor rank. The defining
equalities and inequalities are closed in the product of these compact
intervals. The spectrum is nonempty, for instance by a bipartite
flattening. The maxima exist by the positive lower bound on $L_F$.
An ordinary sum is a restriction of the corresponding direct sum.
Consequently $nh_F(T)\le\log_2 N_n+L_F\max_s\sum_e b_{n,s,e}$.

For the converse, put $r=\max_F h_F(T)/L_F$. For any integer $p>0$
take $b=\lfloor pr\rfloor+1$. Then $ph_F(T)\le prL_F<bL_F\le h_F(Y_b)$.
The tree construction also shows that powers of $Y_b$ supply diagonals
of arbitrary rank. Strict comparison \cite[Lemma~2.2]{OAI} gives an
integer $K_p$ such that for all $\ell\ge1$,
\[
 T^{\otimes p\ell}\preceq\bigoplus_{i=1}^{K_p}Y_b^{\otimes\ell}.
\]
Take $\ell=\lceil n/p\rceil$. Projecting $p\ell-n$ surplus copies of
$T$ to the unit gives $T^{\otimes n}\preceq T^{\otimes p\ell}$.
Restricting the local maps to the individual blocks yields at most
$K_p|E|^\ell$ ordinary summands of $b\ell$ wires each.

At fixed $p$ this count can grow exponentially in $n$. Choose increasing
integers $n_p\ge p^2+p\lceil\log_2 K_p\rceil$ and use block size $p$
for $n_p\le n<n_{p+1}$. Then $p\to\infty$ and
\[
 \frac{\log_2 N_n}{n}\le\frac1p+
 \left(\frac1p+\frac1n\right)\log_2|E|\longrightarrow0,
 \qquad
 \frac{b\ell}{n}=\frac bp\big(1+O(p/n)\big)\longrightarrow r.
\]
An ordinary rank decomposition covers the finite initial segment.

Multiplicativity gives the wire formula. Clearing denominators gives
rational weights, and $\rho_F\le\dist_G$ gives a Lipschitz extension
to real weights, equivalently obtained by rounding large multiples.
\end{proof}

\subsection{Two geometric inputs}
Write $\cM$ for a compact family of pseudometrics on $V$ with edge
lengths at most one. All metric arguments below work under the following
conditions.
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item After identifying zero-distance sites, each table embeds
isometrically into a geodesic $\cat$ space.
\item The family contains the distances of every Euclidean placement
in $\RR^4$ in which the maximum supply-edge length is one.
\end{enumerate}
Sections~\ref{sec:rect}--\ref{sec:angle} hold for every such $\cM$.
Only their application to \eqref{eq:cost} requires the spectral
realization. For $\cM=\{\rho_F\}$, (M1) follows from
\cite[Corollary~3.4 and Theorem~4.3]{OAI}. For (M2),
\cite[Theorem~1.1]{OAI} gives $d_F(u,v)=\|x_u-x_v\|/W$ with a common
positive mean width $W$ that cancels upon normalization. Coincident
sites follow by approximation and compactness. We never require
all $\cat$ tables to be spectral.

We record the inequalities used below. With $m_t$ the point at fraction
$t$ on a geodesic from $A$ to $B$, comparison gives
\begin{equation}\label{eq:cn}
 d(Z,m_t)^2\le(1-t)d(Z,A)^2+t d(Z,B)^2-t(1-t)d(A,B)^2 .
\end{equation}
For a quadrilateral in cyclic order $A,B,Q,D$,
\begin{equation}\label{eq:quad}
 d(A,Q)^2+d(B,D)^2\le
 d(A,B)^2+d(B,Q)^2+d(Q,D)^2+d(D,A)^2.
\end{equation}
Indeed apply \eqref{eq:cn} to the midpoint of $AQ$ from $B,D$ and use
the squared triangle inequality through that midpoint. See also
\cite[Eq.~(4.5)]{OAI} and \cite{BN}. These statements concern each
admissible table separately. A coordinatewise maximum of tables need
not be admissible.

\subsection{A scalar observation and two limiting slopes}
Fix $\cM$ throughout. With $A_w(d)=\sum_{u<v}w_{uv}d(u,v)$ and
$C=\max_{d\in\cM}A_w(d)$, the measured cost at load $q$ is
\[
 B_{uv}(q)=\max_{d\in\cM}\big(A_w(d)+q\,d(u,v)\big).
\]
Each query returns only this optimum. We first take the asymptotic
cost at fixed load and only then vary $q$. Put $k=\dist_G(u,v)$.
Placing each site at its graph distance from $u$ on a line attains
the upper bound $d(u,v)=k$.
\begin{lemma}\label{lem:limit}
Writing $\cM_w$ for the maximizers at zero load, we have
\begin{align}
 B'_{uv}(0+)&=\max_{d\in\cM_w}d(u,v),\label{eq:slope}\\
 \lim_{q\to\infty}B_{uv}(q)/q&=k,\qquad
 D_{uv}(\infty):=\lim_{q\to\infty}D_{uv}(q)
   = C-\max_{\substack{d\in\cM\\d(u,v)=k}}A_w(d).
 \label{eq:sat}
\end{align}
\end{lemma}
\begin{proof}
Testing a background maximizer gives a lower bound on the right
difference quotient. Along $q\downarrow0$, optimizers at $q$ have
background loss at most $qk$, so any limit point is in $\cM_w$.
Their pair distances bound the quotients from above. For large $q$ use
\begin{equation}\label{eq:loss}
 D_{uv}(q)=\min_{d\in\cM}\{C-A_w(d)+q(k-d(u,v))\}.
\end{equation}
It increases weakly from zero and is bounded above by the rightmost
quantity in \eqref{eq:sat}. Each minimizer has $k-d(u,v)\le C/q$.
Compactness gives the matching lower limit. The slope follows as well.
\end{proof}

\section{What a rectangle contributes}\label{sec:rect}
Consider the vertex set $\{0,\ldots,m\}\times\{0,\ldots,n\}$ with
nearest-neighbor supply, $m,n\ge1$. The face indexed by $(i,j)$ has
upper right corner $(i,j)$. Its two diagonals carry demand $J_{ij}>0$
each. No other demands are present. In particular the background
contains only independent two-site wires. We call this the \emph{symmetric} model.
For the two diagonal lengths $d_f^+,d_f^-$ in any admissible table,
\[
 (d_f^+)^2+(d_f^-)^2\le4,\qquad d_f^++d_f^-\le 2\sqrt2 .
\]
The plane square grid attains these bounds simultaneously. Thus
\begin{equation}\label{eq:base}
 C=2\sqrt2\sum_f J_f,\qquad
 C-A_J(d)=\sum_f J_f h_f(d),\qquad
 h_f(d)=2\sqrt2-d_f^+-d_f^-\ge0 .
\end{equation}
Here $A_J$ denotes the score $A_w$ for this background.

\begin{prop}\label{prop:weak}
If $u,v$ differ by $a,b$ steps along the two axes, then
$B_{uv}'(0+)=\sqrt{a^2+b^2}$. Any simultaneous nonnegative collection
of extra wires has first variation equal to the sum of the corresponding
Euclidean prices. On one straight side the increase is exactly linear
at every load, even for simultaneous probes.
\end{prop}
\begin{proof}
At a background optimizer all faces attain equality in
\eqref{eq:base}, since each $J_f>0$. Every side has length one and both
diagonals have length $\sqrt2$. Triangulate the plane grid along one
diagonal per face. Cut the straight segment from $u$ to $v$ where it
meets triangle edges. In a geodesic extension of the optimizing table,
map each cut point to the same fraction along the corresponding edge.
Shared edges have a unique interpolation. Triangle comparison bounds
the distance across each piece by its planar length, including pieces
along edges. Adding gives the Euclidean upper bound. A single plane
placement attains the bound for every pair, so the proof of
\eqref{eq:slope} also gives the joint statement. For pairs on one side,
this placement attains the separate graph bounds as well.
\end{proof}
In particular any two arrays with equal total weight have the same
initial cost and all the same marginal distances. Restricting every
query to one straight side leaves them indistinguishable.

\subsection{Strong loads and an error of sharp order}
Let $R$ be the rectangle between $u$ and $v$, with dimensions $a,b\ge1$.
Write
\[
 N_R=ab,\quad w_R=a+b-1,\quad S_R=\sum_{f\in R}J_f,\quad
 H_R=w_R\sum_{f\in R}J_f^2,\qquad k=a+b .
\]
\begin{theorem}[Rectangle law]\label{thm:rect}
For every $q>0$ the error $E_R(q)=\alpha S_R-D_{uv}(q)$ satisfies
\begin{equation}\label{eq:error}
 0<E_R(q)\le H_R/q,\qquad
 \liminf_{q\to\infty}q E_R(q)\ge \frac{kS_R^2}{2ab}.
\end{equation}
Consequently $D_{uv}(\infty)=\alpha S_R$, and the uniform order $1/q$
cannot be improved even at a fixed positive array.
\end{theorem}
\begin{proof}
Orient steps toward $v$ in the two coordinate directions. If $d(u,v)=k$,
every shortest grid path from $u$ to $v$ saturates the triangle bound.
Each forward diagonal in $R$ can replace two steps on such a path, so
its length is two. The opposite diagonal has length zero by
\eqref{eq:quad}. Hence the loss on $R$ is exactly $\alpha S_R$.

To attain this with zero exterior loss, assign one unit step vector to
each column and each row. A vertex is placed at the sum of the two
corresponding vector prefixes. Choose the forward steps in the crossed
columns and rows to be the same vector. Use a second common direction
for all other columns and a third for all other rows, with the three
directions orthogonal. Every exterior face is a unit square. This
proves the limiting formula by \eqref{eq:sat} and $E_R(q)\ge0$.

For an arbitrary table let $z=k-d(u,v)$ and denote the forward and
opposite diagonal lengths in a crossed face by $2-z_f$ and $d'_f$.
Then $0\le z_f\le2$ and
\[
 d'_f\le\sqrt{4z_f-z_f^2}\le 2\sqrt{z_f}.
\]
In forward coordinates group the faces by the difference of their two
indices. The forward diagonals of each group form part of one shortest
grid path after each such diagonal is counted as two steps. The
triangle inequality therefore gives
\begin{equation}\label{eq:chain}
 z_f\le z,\qquad \sum_{f\in R}z_f\le w_R z .
\end{equation}
By \eqref{eq:loss} the exact error is the maximum over $d\in\cM$ of
\begin{equation}\label{eq:maxerror}
 \sum_{f\in R}J_f(d'_f-z_f)-\sum_{f\notin R}J_f h_f(d)-qz .
\end{equation}
By Cauchy--Schwarz this is at most
$2\sqrt{H_R z}-qz\le H_R/q$. At any maximizing table,
\begin{equation}\label{eq:outside}
 z\le4H_R/q^2,\qquad \sum_{f\notin R}J_f h_f(d)\le H_R/q .
\end{equation}

Finally separate the two previously coincident forward directions by
an angle $2\arcsin s$, $0<s<1$, keeping the exterior directions
orthogonal to their span and to each other. This placement in $\RR^4$
gives
\[
 E_R(q)\ge
 2S_R(s+\sqrt{1-s^2}-1)-q\big(k-\sqrt{k^2-4ab s^2}\big).
\]
Put $s=kS_R/(2abq)$ for large $q$. Taylor expansion gives the stated
lower limit. For any finite $q>0$ the derivative of this lower bound at
$s=0$ is $2S_R>0$.
\end{proof}

\section{Two sides determine the array}\label{sec:inverse}
Use the bottom and left sides of the grid. For $i,j\ge1$ observe
$D_{ij}=D_{(i,0),(0,j)}(q)$, at the same $q$ for every pair. Set
$D_{i0}=D_{0j}=0$. Each rectangle is a prefix. With the mixed
difference $\mix$ defined below, Theorem~\ref{thm:rect} gives
\[
 (\mix X)_{ij}=X_{ij}-X_{i-1,j}-X_{i,j-1}+X_{i-1,j-1},
 \qquad J_{ij}=\alpha^{-1}(\mix D(\infty))_{ij}.
\]
The difference operator has norm at most four in the maximum norm.
Define $P_{ij}=ij(i+j-1)$ and set $P=0$ on either axis. For each
output index write $\mathcal N_{ij}$ for the four terms used in
$\mix$. Let
\[
 \Lambda=\max_{ij}\sum_{(r,s)\in\mathcal N_{ij}}P_{rs},\qquad
 \Gamma=\max_{ij}\max\{P_{ij}+P_{i-1,j-1},\,P_{i-1,j}+P_{i,j-1}\}.
\]

\begin{theorem}[One finite load]\label{thm:inverse}
Suppose $0<L\le J_f\le U$ and put $K=4U+U^2/L$. For two arrays $J,J'$
in this box, with their corresponding tables $D,D'$ at load $q>0$,
\begin{equation}\label{eq:inverse}
 (\alpha-K\Lambda/q)\|J-J'\|_\infty
 \le\|\mix(D-D')\|_\infty
 \le(\alpha+K\Lambda/q)\|J-J'\|_\infty.
\end{equation}
In particular $q>K\Lambda/\alpha$ suffices for unique recovery from
exact data. If the baseline and each loaded price have absolute errors
at most $\ve$, let $\widehat D$ use the same measured baseline throughout.
The direct estimator, clipped entrywise to the box, satisfies
\begin{equation}\label{eq:direct}
 \left\|\left[\frac{\mix\widehat D}{\alpha}\right]_{[L,U]}-J\right\|_\infty
 \le\frac{U^2\Gamma/q+4\ve}{\alpha}.
\end{equation}
\end{theorem}
\begin{proof}
At a maximizing table for \eqref{eq:maxerror}, the coefficients of
the linear dependence on $J$ inside $R$ have absolute sum at most
\[
 2\sum_{f\in R}\sqrt{z_f}
 \le2\sqrt{N_R w_R z}
 \le4U N_R w_R/q.
\]
Indeed $|d'_f-z_f|\le2\sqrt{z_f}$ since $z_f\le2$. Outside $R$ the
coefficient sum is at most $H_R/(Lq)$ by \eqref{eq:outside}. Compare
the maxima at $J$ and $J'$ by testing the first optimizer at the second
array and conversely. The error on each prefix thus satisfies
\[
 |E_{ij}(J,q)-E_{ij}(J',q)|
 \le K P_{ij}\|J-J'\|_\infty/q .
\]
Apply $\mix$ to $D_{ij}=\alpha S_{ij}-E_{ij}$ and use the two triangle
bounds. This proof allows a change of optimizer.

For \eqref{eq:direct} use the nonnegativity of $E$ in
\eqref{eq:error}. Only the larger of the two sums of like signs need
be retained. The baseline cancels in a four-term or two-term difference.
At $(1,1)$ one loaded measurement and the baseline remain. Hence the
net measurement error is at most $4\ve$. Clipping cannot increase the
distance to a point of the box.
\end{proof}

The estimator \eqref{eq:direct} needs no forward solver, but retains
a bias at fixed $q$. With an exact solver, the map
\[
 X\longmapsto
 \left[\alpha^{-1}\mix\big(D+E(X,q)\big)\right]_{[L,U]}
\]
would be a contraction above the stated threshold by the same proof,
with the true array as its fixed point for exact data.

\key{Example}
On a $3$ by $4$ grid with $L=0.02$ and $U=0.10$, one has
$\Lambda=181$, $\Gamma=96$ and $K=0.9$. Thus $q=197$ suffices for
injectivity. At $q=256$ the lower coefficient in \eqref{eq:inverse}
exceeds $0.192$. For $q=10^4$ and $\ve=10^{-5}$, the direct estimator
has maximum error below $0.000165$. The latter statement requires
absolute precision on prices as large as $7q+C$.

\subsection{A limitation imposed by relative error}
Suppose each price has relative error at most $\eta>0$ and there is
no additive offset. If $C\le C_{\max}$ and all queried graph distances are at most
$k_{\max}$, substitute $\ve=\eta(C_{\max}+k_{\max}q)$ in \eqref{eq:direct}.
Balancing the term $U^2\Gamma/q$ against $4\eta k_{\max}q$ minimizes
the bound at
\[
 q_*=\frac U2\sqrt{\frac{\Gamma}{\eta k_{\max}}},\qquad
 \text{minimum bound}=
 \frac{4\eta C_{\max}+4U\sqrt{\eta\Gamma k_{\max}}}{\alpha}
 =O(\sqrt\eta).
\]
For $C_{\max}=3.4$, $k_{\max}=7$ and $\eta=10^{-6}$ in the preceding
example, $q_*\simeq185.16$. Rounding to $185$ gives error below
$0.01254$. This choice optimizes the estimator bound only. Much larger
loads can erase all information about some entries.

\begin{prop}\label{prop:blind}
In the preceding box, suppose only single pairs on the two accessible
sides may be queried, always at $q\ge10^4$. Under adversarial relative
error at most $10^{-6}$ on each total price, the worst-case minimax
error in maximum norm is $0.04$, even with the true baseline.
\end{prop}
\begin{proof}
Set all weights to $0.06$ except $(2,2),(2,3)$, where we put $0.02$
and $0.10$. Interchange these two entries for the second array. The
baselines agree. Same-side prices coincide. For a cross-side query
the two rectangle errors belong to $[0,0.72/q]$. If the prefix sums
coincide, the price difference is at most $0.72/q$. Otherwise $k\ge4$
and it is at most $0.08\alpha+0.72/q<0.06635$. Each price is at least
$qk$, so the sum of allowed error radii is at least $0.02$ in the
first case and $0.08$ in the second. A common answer can be fixed for
every pair and load. This also defeats adaptive queries. The arrays
are $0.08$ apart and the constant estimator $0.06$ attains the bound.
\end{proof}

\subsection{Unordered boundary labels}
Suppose we are given the eight vertices of two complete adjacent
sides in unknown order. The side lengths sum to seven, so up to
transposition the grid is $1$ by $6$, $2$ by $5$ or $3$ by $4$.

\begin{prop}\label{prop:ports}
For $0.02\le J_f\le0.10$, $q\ge1.2$ and absolute error per reading at most
$0.0014$, at most 22 total prices suffice to order the sites up to
reversal, locate the common corner, and obtain all cross-side savings
to within twice this error tolerance. A common additive instrument
offset is allowed.
\end{prop}
\begin{proof}
The boundary vertices in question have the graph distances of a path.
Always $D<0.995$, by \eqref{eq:main}. For endpoints strictly on different
arms, $w_R\le6$ and $\sum_R J_f^2\le0.10S_R$, so
\[
 D\ge(\alpha-0.6/q)S_R>0.0065 .
\]
From any label read all seven other prices. The cheapest is a
neighbor, since $2q-0.995>q+0.0028$. Subtract $q$ from this minimum
to obtain a baseline $\widehat C$ including the common offset. For
each reading the integer
$\lceil(\widehat B-\widehat C-0.01)/q\rceil$ is the correct path length,
by $0.995+0.0028+0.01<1.2$. A farthest label is an endpoint. Six
further prices order all labels by distance from it. The last site
from that endpoint with measured saving below $0.003$ is the common
corner. There remain at most $12-3=9$ cross-side pairs to read in
the largest case, and at most eight in the others.
\end{proof}

\section{Exactly what one pair can see}\label{sec:strip}
Let $u,v$ span an $m$ by $1$ strip with weights $J_1,\ldots,J_m$,
possibly inside a larger grid. Orient it so that the forward diagonal
rises to the right. Set $F(q)=B_{uv}(q)-C$ and
\[
 \Phi(c)=2\sqrt2-\sqrt{2+2c}-\sqrt{2-2c},\qquad
 \ell(z,c)=\sqrt{1+z^2+2zc}.
\]

\begin{theorem}[Strip formula]\label{thm:strip}
For every $q>0$,
\begin{equation}\label{eq:strip}
 F(q)=\min_{\substack{z_i\ge0\\\sum_i z_i=1}}
       \sum_{i=1}^m\max_{0\le c\le1}
          \{q\ell(z_i,c)-J_i\Phi(c)\}.
\end{equation}
In particular, the increment is independent of the exterior weights
and invariant under every permutation of the strip weights.
\end{theorem}

\begin{proof}
In one face write $A,B,Q,D$ for its vertices starting at the lower
left and proceeding counterclockwise. Write $b,t,l,r$ for the bottom,
top, left and right lengths, and $d_+,d_-$ for $AQ,BD$. Set
\[
 c=\frac12\max(0,d_+^2-l^2-r^2)\in[0,1].
\]
Indeed, if $c>0$, \eqref{eq:quad} gives
$0\le d_-^2\le b^2+t^2-2c\le2-2c$, hence $c\le1$.
Since $d_+^2\le2+2c$, the loss is at least $J_i\Phi(c)$.
For $c=0$ this is just nonnegativity of loss.

On the left and right edges interpolate at fractions $x,y$ from the
bottom, $0\le x\le y\le1$, and put $z=y-x$. Applying \eqref{eq:cn}
twice, the squared distance across the face is at most
\begin{align*}
 &(1-x)(1-y)b^2+xy t^2+(1-x)y d_+^2+x(1-y)d_-^2\\
 &\hspace{40mm}{}-x(1-x)l^2-y(1-y)r^2\\
 &\quad\le 1-z+z\big(d_+^2-xl^2-(1-y)r^2\big)
 \le 1+z^2+2zc .
\end{align*}
For the first inequality substitute
$d_-^2\le l^2+r^2+b^2+t^2-d_+^2$ and use $b,t\le1$.
For the second use $(1-x)l^2+yr^2\le1+z$.
For any feasible $z_i$ in \eqref{eq:strip}, take successive fractions
on the vertical edges to be their partial sums. Sum the distances
across faces, subtract the losses and discard nonnegative exterior
losses. This proves the upper bound.

For fixed $z$, the objective inside the maximum is strictly concave
in $c$. The unique maximizer is zero for $z=0$, and is interior for
$z>0$, by the endpoint derivatives. It depends continuously on $z$.
Comparing the two maxima at neighboring values of $z$ by testing
each optimizer in the other problem shows that the derivative of the
maximum is $q(z+c)/\ell(z,c)$. This derivative is zero at zero and
positive otherwise. Therefore the minimizing partition has every
$z_i>0$, and those derivatives agree. For $m=1$ the equality condition
is vacuous.

Use horizontal vectors $U_i=\sqrt{1-c_i^2}\,e_1+c_i e_2$ in the
crossed columns and $V=e_2$ in the crossed row. All other columns
use $e_1$ and all other rows use $e_3$. Place sites by prefix sums.
Only the strip faces lose background value, exactly $J_i\Phi(c_i)$
each. Each vector $U_i+z_i V$ has positive first coordinate, and after
normalization their second coordinates agree by stationarity. Hence
they are parallel with the same orientation. Their lengths add to the
endpoint distance. This attains the bound for one admissible table.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=1.35cm,font=\small]
\begin{scope}
 \draw[linecol,thick,step=1] (0,0) grid (3,1);
 \draw[rust,very thick] (0,0)--(1,.22)--(2,.68985)--(3,1);
 \foreach \x/\y in {0/0,1/.22,2/.68985,3/1}
    \fill[rust] (\x,\y) circle (1.8pt);
 \foreach \x/\n in {.5/1,1.5/2,2.5/3}
    \node[ink] at (\x,-.21) {$J_{\n}$};
 \node[slate] at (1.5,1.33) {Interpolation on the grid};
\end{scope}
\begin{scope}[shift={(5.1,-.36)},scale=.82]
 \coordinate (a) at (0,0);
 \coordinate (b) at (.96,.28);
 \coordinate (c) at (1.95875,.33);
 \coordinate (d) at (2.93855,.53);
 \foreach \v in {a,b,c,d}{\draw[linecol,thick] (\v)--++(0,1);}
 \draw[linecol,thick] (a)--(b)--(c)--(d);
 \draw[linecol,thick] (0,1)--(.96,1.28)--(1.95875,1.33)--(2.93855,1.53);
 \draw[jade,very thick] (a)--(2.93855,1.53);
 \foreach \x/\y in {0/0,.96/.49984,1.95875/1.01985,2.93855/1.53}
    \fill[jade] (\x,\y) circle (2.2pt);
 \node[slate] at (1.47,2.06) {A common direction};
\end{scope}
\end{tikzpicture}
\caption{The upper bound cuts a path at fractions on successive
vertical edges. In an attaining placement, the resulting segments
lie on a single line. The drawing illustrates the alignment condition.}
\label{fig:strip}
\end{figure}

\subsection{Recovering a multiset of arbitrary size}
The attaining placement suggests a way to eliminate the partition.
Put $U_i(t_i)=\sin t_i\,e_1+\cos t_i\,e_2$, $V=e_2$ and
$b(t)=-\Phi(\cos t)$. Every choice of angles is feasible, and
Theorem~\ref{thm:strip} shows that some choice attains the optimum. Hence
\[
 F(q)=\max_{0\le t_i\le\pi/2}
 \left\{q\left\|V+\sum_i U_i(t_i)\right\|+\sum_iJ_i b(t_i)\right\}.
\]
This first-quadrant vector has length equal to its largest projection
on $\sin a\,e_1+\cos a\,e_2$ for $0\le a\le\pi/2$. Taking the maximum
over the $t_i$ first and writing $x=1/q$ gives
\begin{align}
 xF(1/x)&=\max_{0\le a\le\pi/2}
      \left\{\cos a+\sum_{i=1}^m h(xJ_i,a)\right\},
       \quad x>0,\label{eq:dual}\\
 h(s,a)&=\max_{0\le t\le\pi/2}
     \{\cos(t-a)+s\,b(t)\},\qquad
 b(t)=2\big(\cos(t/2)+\sin(t/2)-\sqrt2\big).
 \label{eq:h}
\end{align}

\begin{theorem}[Identification up to permutation]\label{thm:multi}
Two positive lists of length $m$ have the same multiset of weights
if and only if their increments $F(q)$ agree on an infinite set of
distinct positive loads. The coefficients of $x^1,\ldots,x^m$ in
$xF(1/x)$ at $0+$ also determine this multiset.
\end{theorem}
\begin{proof}
\emph{Why an infinite sample suffices.}
Consider the joint maximum in \eqref{eq:dual}--\eqref{eq:h} for $x>0$.
At $a=\pi/2$ the partial derivative in $a$ is negative. For $a<\pi/2$,
the derivative in each $t_i$ is positive at zero and negative at
$\pi/2$. Thus every maximizing $t_i$ is interior, and at $a=0$ the
derivative in $a$ is $\sum_i\sin t_i>0$. The maximum is therefore
interior. The Hessian is negative definite throughout the open
box. Indeed $\cos a$ and $xJ_i b(t_i)$ have negative second derivatives
in their respective variables, while each $\cos(t_i-a)$ is concave.
Strict concavity gives uniqueness, and the implicit function theorem
gives analytic dependence on $x$.

As $x\downarrow0$ the optimizer tends to the unique maximum $a=t_i=0$
of the limiting objective. There the negative Hessian has quadratic
form $da^2+\sum_i(dt_i-da)^2$, so $xF(1/x)$ extends analytically
through zero. At the other end, as $q\downarrow0$, the unscaled
objective forces $t_i\to\pi/2$. The stationarity equations
\[
 \sin a=\sum_i\sin(t_i-a),\qquad
 q\sin(t_i-a)=J_i b'(t_i)
\]
then give $a\to\arctan m$. Their Jacobian in $(a,t_1,\ldots,t_m)$
at the limit is triangular with nonzero diagonal
$\sqrt{1+m^2},-J_i b''(\pi/2)$. Thus $F(q)$ extends analytically
through $q=0$. At a finite accumulation point of the loads, apply the
identity theorem to $F$. If the loads are unbounded, apply it to
$xF(1/x)$ at $x=0$. Either case gives equality for all positive loads.

\emph{What the coefficients determine.}
Near $(s,a)=(0,0)$ the maximizing $t$ in \eqref{eq:h} solves
\begin{equation}\label{eq:branch}
 \sin(t-a)=s\big(\cos(t/2)-\sin(t/2)\big).
\end{equation}
This equation has derivative one in $t$ at the origin after moving
all terms to the left. Its analytic branch gives the maximum for
small nonnegative $s,a$ by concavity. Write $h_k(a)=[s^k]h(s,a)$.
The envelope derivative gives $h_1(a)=b(a)$, so $h_1(0)=-\alpha$.
Set $y=\sin t(s,0)$. By \eqref{eq:branch} and the half-angle identities,
\[
 y=s\sqrt{1-y},\qquad
 h_s(s,0)=2\sqrt{1+y}-2\sqrt2 .
\]
Lagrange inversion \cite[Theorem~2.1.1]{Gessel} gives, for $k\ge2$,
\begin{equation}\label{eq:coef}
 h_k(0)=\frac{1}{k(k-1)}
   [y^{k-2}](1+y)^{-1/2}(1-y)^{(k-1)/2}.
\end{equation}
This has strict sign $(-1)^{k-2}$. Indeed, substitute $y=-v$.
For odd $k$, the product becomes a polynomial with nonnegative
coefficients and constant term one times $(1-v)^{-1/2}$. For even
$k$, it becomes $(1+v)^{k/2}(1-v^2)^{-1/2}$ and the requested
degree is even. In each case the coefficient is positive.

Let $p_k=\sum_iJ_i^k$. If two lists of length $m$ first differ in
their power sums at $k$, the two outer objectives at a \emph{common}
$a$ differ by
\[
 x^k h_k(a)(p_k-p'_k)+O(x^{k+1}),
\]
uniformly for $a$ near zero. Their optimized difference is bounded
above and below by this expression evaluated at the two respective
maximizers. Both are $O(x)$, so the leading difference is exactly
$x^k h_k(0)(p_k-p'_k)$. Thus equality of the first $m$ coefficients
forces equality of $p_1,\ldots,p_m$. Newton's identities determine the
monic polynomial with the weights as roots. The converse follows from
Theorem~\ref{thm:strip}.
\end{proof}

For instance $h_2(0)=1/2$ and $h_1'(0)=1$. The maximizing direction
satisfies $a(x)=p_1x+O(x^2)$ by stationarity. Substitution yields
\begin{equation}\label{eq:second}
 D(q)=\alpha p_1-\frac{p_1^2+p_2}{2q}+O(q^{-2}).
\end{equation}
In particular the lower constant in \eqref{eq:error} is attained on
a uniform strip. At the opposite end, writing $d_0=\sqrt{m^2+1}$,
\begin{equation}\label{eq:weakstrip}
 F(q)=q d_0+\frac{q^2}{\sqrt2\,d_0^2}\sum_i J_i^{-1}+O(q^3)
       \qquad(q\downarrow0).
\end{equation}
To see this, take $z_i=1/m$ in \eqref{eq:strip}. The maximizing
$c_i$ tend to zero. Since $\Phi(c)=c^2/(2\sqrt2)+O(c^4)$ and
$\ell_c(1/m,0)=1/d_0$, stationarity gives
$c_i=\sqrt2 q/(J_i d_0)+O(q^2)$ and the asserted upper expansion.
For a lower bound take these leading values in the vector placement.
The endpoint distance is $d_0+\sum_i c_i/d_0+O(\sum_i c_i^2)$,
which gives the same expansion. All expansions hold for fixed positive
weights. Recovery of high-order coefficients from noisy samples may be
ill-conditioned. Theorem~\ref{thm:multi} makes no stability assertion.

\section{An angle defect from three boundary pairs}\label{sec:angle}
Equality of the two diagonal weights is essential to the rectangle
law. We now exhibit an exterior contribution that can be measured
exactly. We work on a two-by-two grid, with one inaccessible interior
vertex. In each face let $x$ denote the length of the rising diagonal
and $y$ the length of the falling diagonal. Fix $j>0$, write
$R_0=\sqrt2 j$, and prescribe the weights
\begin{equation}\label{eq:weights}
 (p,r)=j\big(\sqrt{1+\sin\theta},\sqrt{1-\sin\theta}\big)
      =R_0\big(\cos\phi_\theta,\sin\phi_\theta\big),\qquad
 \phi_\theta=\pi/4-\theta/2 .
\end{equation}
Use $\theta=0$ on both lower faces and $\theta_1,\theta_2$ from left
to right on the upper faces, with $|\theta_i|\le\pi/4$.

\subsection{The surface defined by local prices}
Each score $px+ry$ is at most $2R_0$ by \eqref{eq:quad} and
Cauchy--Schwarz. For simultaneous equality, take the two horizontal
steps $U_1=e_1,U_2=e_2$, the lower vertical step $V_1=e_3$, and
\[
 V_2=\sin\theta_1\, e_1+\sin\theta_2\, e_2+
 \sqrt{1-\sin^2\theta_1-\sin^2\theta_2}\,e_3 .
\]
Take prefix sums as before. Our angle range makes the radical real.
This gives $C=8R_0$ for all parameters. At \emph{every} optimizer
all sides have length one and $(x,y)=2(p,r)/R_0$ in each face, by
the equality conditions. These are also the local marginal prices
by \eqref{eq:slope}.

Realize the six local prices of each face as the distances of a
Euclidean unit rhombus and glue equal sides by the grid incidence.
The angle at its lower left is $\pi/2-\theta$. The four angles at
the interior vertex are two right angles, $\pi/2+\theta_1$ and
$\pi/2-\theta_2$. The signed angle defect in the usual polyhedral
sense \cite{Sullivan} is
\begin{equation}\label{eq:kappa}
 \kappa=2\pi-\textstyle\sum_{\text{incident faces}}\text{angle}
       =\theta_2-\theta_1 .
\end{equation}
This is an intrinsic quantity of the glued surface. Its path metric
need not coincide with any global optimizing distance table. Positive
defect here is consistent with (M1).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.27cm,y=1.27cm,font=\small]
\begin{scope}
 \fill[pale] (0,1) rectangle (2,2);
 \draw[linecol,thick,step=1] (0,0) grid (2,2);
 \foreach \x in {0,1,2}\foreach \y in {0,1,2}
    \fill[slate] (\x,\y) circle (1.6pt);
 \node[ink] at (.5,1.5) {$\theta_1$};
 \node[ink] at (1.5,1.5) {$\theta_2$};
 \draw[rust,thick] (0,1)-- (1,0);
 \draw[rust,thick,dashed] (0,1)--(2,0);
 \draw[jade,very thick] (0,2)--(2,2);
 \foreach \x/\y in {0/1,1/0,2/0,0/2,2/2}
    \fill[rust] (\x,\y) circle (2.6pt);
 \node[above,jade] at (1,2.07) {$D_T$};
 \node[below,rust] at (1,-.07) {$D_{11}$};
 \node[below,rust] at (2,-.07) {$D_{21}$};
 \node[left,rust] at (-.05,1) {$A$};
\end{scope}
\begin{scope}[shift={(4.25,.45)}]
 \fill[pale] (0,0) rectangle (2,1);
 \draw[linecol,thick] (0,0) rectangle (2,1);
 \draw[slate,densely dashed] (1,0)--(1,1) node[midway,right] {$s$};
 \draw[rust,very thick] (0,0)--(1,1)--(2,0);
 \draw[jade,very thick] (0,0)--(2,0);
 \foreach \x/\name in {0/A,1/B,2/{Q}}
   \fill[jade] (\x,0) circle (2.3pt) node[below=3pt] {$\name$};
 \fill[rust] (1,1) circle (2.3pt) node[above=3pt] {$Z$};
 \node[rust] at (.30,.64) {$x_1$};
 \node[rust] at (1.70,.64) {$y_2$};
 \node[slate] at (1,-.73) {Midpoint constraint};
\end{scope}
\end{tikzpicture}
\caption{Left, the three queries use five boundary sites. The lines
join endpoints and do not prescribe routing. Right, at saturation of
the longer lower query, $B$ is the midpoint of $AQ$. Comparison from
$Z$ couples two diagonals of the unprobed row.}
\label{fig:angle}
\end{figure}

\subsection{A sign-dependent pair of bounds}
Use the three pairs in Figure~\ref{fig:angle}. Explicitly, denote by
$D_{11},D_{21},D_T$ the savings for
\[
 ((0,1),(1,0)),\qquad ((0,1),(2,0)),\qquad ((0,2),(2,2)),
\]
respectively, at graph distances $2,3,2$. Write $D^\infty$ for the
corresponding limit in \eqref{eq:sat}.

\begin{theorem}[Defect recovery]\label{thm:angle}
For the family \eqref{eq:weights},
\begin{align}
 D_{11}^\infty&=\alpha j,\label{eq:scale}\\
 M:=\max\{D_{21}^\infty-2D_{11}^\infty,\,D_T^\infty\}
  &=4R_0\big(1-\cos(\kappa/4)\big).\label{eq:angle}
\end{align}
The first entry of the maximum attains the value for $\kappa\ge0$,
the second for $\kappa\le0$. Thus the data determine $R_0$ and
$|\kappa|=4\arccos(1-M/(4R_0))$.
\end{theorem}
\begin{proof}
\emph{Attainable scores.}
By \eqref{eq:sat} we minimize background loss subject to saturation
of the queried distance. For the first pair the lower left face must
flatten, losing $\alpha j$. Keep $U_1,U_2,V_2$ from the baseline and
take $V_1=-U_1$. This saturates the pair and preserves all other
scores, proving \eqref{eq:scale}.

Put $\mu=(\theta_1+\theta_2)/2$ and $M_*=4R_0(1-\cos(\kappa/4))$.
Take $U_1=U_2=U$, $V_1=-U$, with $U,V_2$ unit vectors satisfying
$\langle U,V_2\rangle=\sin\mu$. The second pair has distance three.
The lower row loses $2\alpha j$. Each upper face has diagonal vector
\[
 (x_*,y_*)=2(\cos\phi_\mu,\sin\phi_\mu).
\]
Its angle to the weight vector is $|\kappa|/4$, so the upper row loses
$M_*$. Changing $V_1$ to a unit vector perpendicular to $U$ restores
the lower row, with the third pair at distance two. These placements
show that both entries of the maximum are at most $M_*$.

\emph{A constraint on the upper row.}
Suppose $\kappa\ge0$ and the second pair saturates. The lower faces
both flatten. The points $A=(0,1)$, $B=(1,1)$, $Q=(2,1)$ are on
a geodesic in this order with $B$ the midpoint, since the path through
them followed by a final vertical step has length at most three.
Let $Z=(1,2)$ and $s=d(B,Z)$. Write $x_i,y_i$ for the upper diagonal
lengths and $p_i,r_i$ for their weights. Since $x_1=d(A,Z)$ and
$y_2=d(Q,Z)$, \eqref{eq:cn} and \eqref{eq:quad} give
\begin{equation}\label{eq:pair}
 X:=x_1^2+y_2^2\ge 2+2s^2,\qquad
 x_i^2+y_i^2\le 3+s^2 .
\end{equation}
In Euclidean space the midpoint formula would give $X=2+2s^2$,
so straightening this row would work for either sign of $\kappa$.
In a $\cat$ space the inequality can be strict, as on a tripod
with center $B$ and endpoints $A,Q,Z$. The choice of row lets us
use the resulting slack with the correct sign.

\emph{An exact loss identity.}
Define $a_i=p_i/(2x_*)$, $b_i=r_i/(2y_*)$. By the sine difference
identity and $\phi_{\theta_1}-\phi_\mu=\phi_\mu-\phi_{\theta_2}
=\kappa/4$,
\[
 b_1-a_1=a_2-b_2=\lambda
       =\frac{R_0\sin(\kappa/4)}{2\cos\mu}\ge0.
\]
Write $u_i=3+s^2-x_i^2-y_i^2$ and $v=X-2-2s^2$. Let $P_*$ and $P$
be the upper scores at the common angles and at the table being tested.
The tangent inequality for the square root has an exact remainder.
Expanding $p_i(x_*-x_i)=a_i(x_*^2-x_i^2)+a_i(x_i-x_*)^2$ and its
$y$ analogue gives
\begin{align}
 P_*-P
 &= \sum_{i=1}^2\big[a_i(x_i-x_*)^2+b_i(y_i-y_*)^2\big]\nonumber\\
 &\quad +b_1u_1+a_2u_2+\lambda v+(a_1+b_2)(1-s^2).
 \label{eq:tangent}
\end{align}
Indeed the part after the squares is
$b_1(4-x_1^2-y_1^2)+a_2(4-x_2^2-y_2^2)+\lambda(X-4)$.
Every term in \eqref{eq:tangent} is nonnegative by \eqref{eq:pair}.
Equality forces $s=1$ and $(x_i,y_i)=(x_*,y_*)$ for both faces.
Thus the second query incurs the full upper loss $M_*$ in addition
to the two lower losses.

For $\kappa\le0$, saturate the third pair. Turn the upper row upside
down, interchanging its top and bottom edges. The rising and falling
diagonals switch, hence the parameters become $-\theta_i$ and the
difference becomes $-\kappa\ge0$. The new bottom is straight at
saturation. The same calculation forces the loss $M_*$, and the lower
row can contribute at most its baseline score. This proves
\eqref{eq:angle} in both orders.
\end{proof}

Fix $j$ and increase $\kappa$ from zero to a positive value. The
lower demands and total baseline cost stay fixed, yet the longer
lower query loses an additional $M_*$. Thus the rectangle law can
fail through a change outside the rectangle. The maximum in
\eqref{eq:angle} gives the magnitude of the defect. Whether the full
response determines its sign remains open.

\key{Compatibility of the background}
Both here and in the symmetric model a single placement attains all
face maxima, even when the glued surface has positive defect. This
can fail on the same grid. In each face call the diagonal joining
two neighbors of the center the inner diagonal. Assign the inner
and other diagonals weights $(1,\sqrt{15})$ in three faces and
$(\sqrt{15},1)$ in the fourth. Joint equality would force the four
inner lengths to be $1/2,1/2,1/2,\sqrt{15}/2$ by Cauchy--Schwarz.
They form a cycle, yet the longest exceeds the sum of the other three.
By compactness, $C$ is strictly below the sum $4\cdot 2\sqrt{1+15}=32$
of the four local maxima.

\subsection{Finite loads and absolute errors}
Let $\widehat M$ use the same maximum as in \eqref{eq:angle} with
the three measured finite-load savings. Use one common baseline and
one total price for each pair, each with absolute error at most $\ve$.

\begin{prop}\label{prop:anglefinite}
Set $\lambda_0=R_0\sin(|\kappa|/4)/(2\cos\mu)$, where
$\mu=(\theta_1+\theta_2)/2$. If $q>2\lambda_0$, then
\begin{equation}\label{eq:finiteangle}
 M-\frac{(4j+4\lambda_0)^2}{4(q-2\lambda_0)}-4\ve
 \le \widehat M\le M+\frac{2j^2}{q}+4\ve .
\end{equation}
Also $|\widehat D_{11}-\alpha j|\le j^2/q+2\ve$.
\end{prop}
\begin{proof}
For the first pair the witness in Theorem~\ref{thm:angle} has no
exterior loss. Each exterior face has nonnegative loss even with
unequal weights. The one-face estimate in \eqref{eq:maxerror} therefore
gives $0\le D_{11}^\infty-D_{11}(q)\le j^2/q$. Since all savings
are bounded by their limits, this gives the upper bound before
measurement errors.

Use the pair guaranteed to attain the maximum, reflecting the upper
row when appropriate. Let $z$ be the shortfall of its distance from
its graph bound. In the notation of the reflected or original row
we have $d(A,Q)\ge2-z$, using at most one additional vertical edge.
For $z\le2$ let $P_0$ be the actual midpoint of $AQ$. Then
\[
 d(B,P_0)^2\le1-(2-z)^2/4\le z,\qquad
 d(Z,P_0)^2\ge s^2-2\sqrt z .
\]
The second inequality uses $s\le1$ and the reverse triangle inequality,
with zero as a lower bound when $s<\sqrt z$. Applying \eqref{eq:cn}
from $Z$ now gives
\[
 X\ge 2+2s^2-4\sqrt z-2z ,
\]
also true for $z>2$ since the right side is then negative. In
\eqref{eq:tangent} the upper row can thus regain at most
$\lambda_0(4\sqrt z+2z)$. For the longer lower query each of the
two lower faces regains at most $2j\sqrt z$ by \eqref{eq:chain}.
For the top query the lower row was already optimal. Hence the
shortfall in the chosen saving is bounded by
\[
 \max_{z\ge0}\big\{(4j+4\lambda_0)\sqrt z-(q-2\lambda_0)z\big\}
 =\frac{(4j+4\lambda_0)^2}{4(q-2\lambda_0)} .
\]
Subtracting $2D_{11}(q)$ in the first branch can only improve this
lower bound compared with subtracting $2D_{11}^\infty$. The common
baseline has coefficient $-1$ in that branch, and the two loaded prices
have coefficients $-1,2$. The second branch uses two prices. Taking
a maximum increases neither error beyond $4\ve$.
\end{proof}

\key{Resolution near zero}
The expansion $M=R_0\kappa^2/8+O(R_0\kappa^4)$ shows why small
defects are hard to distinguish. For a concrete comparison take
$j=0.06$, $q=256$ and $\ve=10^{-5}$. The two cases below have equal
baseline. The bounds on $\widehat M$ follow from \eqref{eq:finiteangle}.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
$(\sin\theta_1,\sin\theta_2)$ & $|\kappa|$ & Guaranteed separation\\
\midrule
$(0.1,0.1)$ & $0$ & $\widehat M\le0.000068125$\\
$(-0.1,0.1)$ & $2\arcsin(0.1)\simeq 11.4783^\circ$ &
$\widehat M>0.00032512$\\
\bottomrule
\end{tabular}
\end{center}
For the second row, $\lambda_0<0.036j$, and the load correction on
the left of \eqref{eq:finiteangle} is less than $4.30j^2/q$.
These are deterministic bounds for a specified family of exact rates.

\section{Reproducibility and limits}\label{sec:check}
The author used OpenAI Codex to derive candidate formulas, test proof
steps and write the three programs below. The checks use alternative
representations of the same quantities. The proofs do not rely on numerics.

\key{Rectangles}
\texttt{check\_rectangles.py} verifies the chains for $a,b\le12$,
the inverse constants by rational bounds and all $8!$ permutations
of a synthetic response table. The table need not be realizable.

\key{Strips}
\texttt{check\_strip.py} checks \eqref{eq:coef} through degree 32
using $y=s\sqrt{1+s^2/4}-s^2/2$ and a square-root recurrence.
It also encloses 50 finite-load savings by rational bounds. Here is
the certificate. Substitute $u=\sqrt{2-2c}$ into \eqref{eq:strip}
and use $\sum_i z_i=1$. Then
\begin{align*}
 D(q)&=\max_{z_i\ge0,\,\sum z_i=1}\sum_i\min_{0\le u\le\sqrt2}
                 f_i(z_i,u),\\
 f_i(z,u)&=J_i(2\sqrt2-\sqrt{4-u^2}-u)
          +q\big(1+z-\sqrt{(1+z)^2-zu^2}\big).
\end{align*}
At fixed feasible $z_i$ these functions are convex in $u$. Minimizing
a tangent on the interval gives a lower bound on each minimum. An
upper bound follows from \eqref{eq:loss} using horizontal steps
$(u_i\sqrt{4-u_i^2}/2,1-u_i^2/2)$ and vertical step $(0,1)$.
A floating-point solve proposes $z_i,u_i$. Integer square roots bound
the radicals after rationalization of these inputs. Thus the enclosures
do not depend on accuracy claims for the solver. For example, at
$J=(0.02,0.08,0.06)$ and $q=256$ the saving lies in
$[0.132478058576,0.132478058577]$.

\key{Defects}
\texttt{check\_defect.py} checks the numerical example by radical
bounds, \eqref{eq:tangent} on 108 rational inputs and the four placements
on a $31$ by $31$ angle grid. A floating-point test drops the squares
in \eqref{eq:tangent} and maximizes the resulting bound over the
36 squared distances subject to graph, four-point and saturated row
constraints, including midpoint comparison. All 132 optima at $j=1$
agree with the witness within $10^{-9}$.

Two questions remain. Can we compute exact finite-load prices on
general symmetric rectangles, as needed by the iteration in
Section~\ref{sec:inverse}? Which demands remain identifiable when
the face maxima are incompatible?

\section*{Acknowledgements}
\textbf{AI disclosure.} The author used OpenAI Codex for proof development, literature
searches, code, text and figures. The author checked the proofs and
computations and verified citations against the original sources.

\key{Data availability}
The three verification programs, their inputs and the numerical
results were submitted separately to the journal. They are not
included in this preprint.

\end{document}